\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=23.5mm,bottom=24.5mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Signed Integer Marginals and Point Separation in Finite Subdirect Products},
 pdfsubject={Integral obstructions for finite subdirect products},
 pdfkeywords={subdirect product, integer marginal, point separation, group cohomology}}
\newcommand{\runningtitle}{Signed Integer Marginals and Point Separation}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ev}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Map}{\operatorname{Map}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\begin{document}
\title{Signed Integer Marginals and Point Separation\\in Finite Subdirect Products}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $H$ be a subdirect product of finite groups. A tuple passes the
integer marginal test if one signed integer combination of elements
of $H$ gives its point mass in every coordinate. We show that four
is the least number of coordinates for which a tuple outside $H$ can
pass. Five is the least number for which all pairwise compatible
tuples can pass while some are missing. On five coordinates the index
of $H$ in the pairwise closure can be arbitrarily large even when
every pairwise consistent family of integer marginals lifts.
On four coordinates, suppose the pairwise and triple closures
coincide and strictly contain $H$. For a prescribed action on the
abelian translation group $A$ of the coset space, the passing cosets,
including the origin, form an invariant subgroup of $A[2]\cap 2A$.
Every such subgroup occurs. The proof uses
descent of functions and simultaneous extension of alternating forms
on four subspaces in characteristic two. For finite abelian $p$-groups
we determine the exact block size at each modular precision and the
shortest products that require it.
\end{abstract}


\section{How many coordinates can conceal a missing point?}

Consider the four even words $000,011,101,110$. Can one assign integer
weights to these words so that each coordinate has mass one at $1$
and zero at $0$? The sum of the three first moments would be three,
whereas every word contributes an even number. With rational weights
the answer changes. Assign $-1/2$ to $000$ and $1/2$ to each other word.
For some nonabelian groups a missing point can be concealed using integer weights alone.

Let $H\le G=\prod_{i=1}^n G_i$ be a subgroup of a finite product of
finite groups, with $n\ge1$. Assume each coordinate projection of $H$
is onto. Write $\pi_J$ for projection to the coordinates in $J$ and set
\[
 H^{[k]}=\{t\in G:\pi_J t\in\pi_J H
                      \text{ whenever }1\le |J|\le k\}.
\]
For a finite set $X$, let $\Z[X]$ be free with basis $[x]$, $x\in X$.
Define $\delta(t)=([t_i])_i$ and let
\begin{equation}\label{test}
 \T(H)=\left\{t\in G:\ \sum_{h\in H}n_h[h_i]=[t_i]\ \text{for all }i
          \text{ with the same }(n_h)\in\Z^H\right\}.
\end{equation}
The coefficients automatically sum to one. If they were nonnegative
the only possibility would be a single witness. With signs allowed,
multiplication of lifts in $\Z[H]$ and inversion of basis elements
show that $\T(H)$ is a subgroup. We will see that $H\le \T(H)\le H^{[2]}$.
Call a tuple in $\T(H)\setminus H$ an \emph{undetected point}.

\subsection{Two different thresholds}

The marginal map sends $[h]$ to $\delta(h)$. Denote its image by $L_H$.
Let $L_2(H)$ consist of families of integer marginals whose restriction
to each pair has a signed integer lift on that pair projection.
For one coordinate impose no condition. Define the additive quotient
\[
                         \Omega(H)=L_2(H)/L_H .
\]
For a pairwise compatible $t$, its point masses give a class
$\delta(t)+L_H$ in $\Omega(H)$. The test accepts $t$ precisely when
this class is zero. Thus $\Omega(H)=0$ is sufficient for all such
points to pass. It also requires lifting families that are not point
masses. Section~\ref{stars} gives examples separating the two conditions.

\begin{mainA}[Sharp thresholds]
The following minima are taken over finite subdirect products.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Condition & Least $n$\\
\midrule
$H<\T(H)$ & $4$\\
$H<\T(H)=H^{[2]}$ & $5$\\
$H<H^{[2]}$ and $\Omega(H)=0$ & $5$\\
\bottomrule
\end{tabular}
\end{center}
On four coordinates, examples of class two satisfy
$H<\T(H)<H^{[2]}=H^{[3]}$ with both successive indices $2^d$
for any $d\ge1$. For every $n\ge5$ and $d\ge1$ there are examples
of class two and exponent four with
\[
 H^{[2]}=H^{[n-1]}=T,\quad H\trianglelefteq T,\quad
 T/H\cong\F_2^d,\quad L_H=L_T=L_2(H).
\]
\end{mainA}

For the classification on four coordinates, suppose
$T=H^{[2]}=H^{[3]}>H$. Each coordinate axis of $T$ acts on the
left cosets of $H$ in $T$ through the same regular abelian
permutation group $A$. Identify the cosets with $A$ by taking $H$
as origin. Conjugation on $A$ factors through the largest common
quotient $C$ of the four coordinates of $T$ in the sense of
Section~\ref{relative}. Write $A[2]=\{a:2a=0\}$.

\begin{mainB}[Four-coordinate classification]
Fix a nonzero finite abelian group $A$, a finite group $C$ and an
action $\sigma$ of $C$ on $A$. Consider four-coordinate products
with $H<T=H^{[2]}=H^{[3]}$ inducing these data. Under the identification
$T/H\simeq A$ of sets, the possible images $U$ of the passing cosets
$\T(H)/H$ are exactly the subgroups satisfying
\[
                   U\le A[2]\cap 2A,\qquad \sigma(C)U=U .
\]
For each such example
\[
 [\T(H):H]=|U|,\qquad [T:\T(H)]=|A/U|,\qquad
 L_T/L_H\cong\bigoplus_{c\in C}A/U .
\]
The realizing examples may be taken with an abelian kernel in the map $B\to C$ of Section~\ref{relative}.
\end{mainB}

The coset $H$ corresponds to $0\in U$. The undetected points are
the union of the other $|U|-1$ cosets. We do not assume $H$ normal
in $T$. For $A=\Z/4$, the possibilities are $U=0$ and
$U=\{0,2\}$. For $A=(\Z/2)^2$ only $U=0$ occurs. The order of $A$
alone therefore does not determine whether a point can be missed.

\subsection{Proof strategy and related work}

Section~\ref{arith} shows that $\Omega(H)$ is finite.
Section~\ref{relative} proves exactness on products of at most three
factors. Section~\ref{stars} exhibits complete failure on five factors.
The four-coordinate case depends on the translation group.
Sections~\ref{reduction}--\ref{descent} constrain the passing cosets
by reducing the problem to four quotients of an abelian group.
Section~\ref{real} constructs every allowed subgroup and completes
both proofs. Section~\ref{precision} changes the test by allowing
larger blocks and modular coefficients.

\paragraph{Relation to affine integer programming.}
Test~\eqref{test} is an instance of the basic affine integer programming
relaxation (AIP) in constraint satisfaction \cite{CZ}. Take distinct
variables $x_i$, one constraint $(x_i)_i\in H$, and the unary constraints
$x_i=t_i$. One may use the disjoint union of the $G_i$ as domain.
Each unary constraint has one allowed value, so its weight is one.
Eliminating these weights leaves exactly \eqref{test}, with one
variable $n_h$ per allowed tuple. A nonnegative relaxation with
the same pins is exact, since any positive weight must agree with
all pins.

Lichter and Pago \cite{LP} prove limitations of affine relaxations
for systems of constraints, including group-coset instances.
Zhuk \cite{Zhuk} studies levels of affine integer programming with
singleton strengthening. We study the basic relaxation for one subgroup constraint
with every variable pinned, before any pruning of the allowed tuples. Theorem~A minimizes the arity of that constraint.
Theorem~B determines all the passing cosets for a given action.
Neither theorem concerns the complexity of solving a constraint
language.

\paragraph{Other comparisons.}
Neuen and Schweitzer \cite{NS} describe the abelian nature of
dependencies involving all three factors of a subdirect product.
Section~\ref{relative} computes the change in the integer marginal
lattice and uses it to prove exactness on three factors.
Abramsky and Brandenburger \cite{AB} relate no-signalling to signed
real extensions, and Car\`u \cite{Caru} studies false positives
for cohomological tests of contextuality. Our coefficients are
integers and the allowed global tuples are precisely the elements
of $H$.

\section{The integral obstruction}\label{arith}
Set $K_i=\ker(H\to G_i)$ and let $K_*=\prod_i K_i\le H$ be their
product inside $H$. Two values in
$G_i,G_j$ occur together precisely when they agree in $H/K_iK_j$.
Indeed their preimages in $H$ are cosets of $K_i,K_j$, and this is
the criterion for intersection. Within each common fiber the pair
relation is complete bipartite. Prescribed integer row and column
sums of equal total can be filled using one row and one column.
Consequently $L_2(H)$ is the kernel of the map taking all differences
of marginals on the common quotients, and $\delta(t)\in L_2(H)$
if and only if $t\in H^{[2]}$.

Put $E=\bigoplus_i\Z[G_i]$. A tuple passes the test modulo
$m\ge2$ if $\delta(t)\in L_H+mE$.

\begin{proposition}\label{tors}
The lattice $L_2(H)$ is the saturation of $L_H$
in $E$, and $\Omega(H)$ is the torsion subgroup of $E/L_H$.
It is annihilated by $|K_*|$. For $u\in L_2(H)$ and $m\ge2$,
\begin{equation}\label{mod}
        u\in L_H+mE\quad\Longleftrightarrow\quad
        u+L_H\in m\Omega(H).
\end{equation}
For point masses the test modulo any multiple $m\ge2$ of $|K_*|$
is equivalent to the integer test.
\end{proposition}
\begin{proof}
The kernel description makes $L_2(H)$ saturated. For any normal
subgroup $K$ of $H$, put $e_K=|K|^{-1}\sum_{x\in K}[x]\in\Q[H]$.
These central idempotents satisfy $e_Ke_J=e_{KJ}$ by counting
factorizations. Multiplication by $e_K$ identifies the quotient
group algebra with $\Q[H]e_K$. For $u\in L_2(H)$ choose arbitrary
integral lifts $b_i\in\Z[H]$ of $u_i$. Put $e_i=e_{K_i}$. Then
$b_i e_i e_j=b_j e_i e_j$. Hence
\[
 b=\sum_i b_i e_i\prod_{j<i}(1-e_j)
 \quad\text{satisfies}\quad b e_k=b_k e_k
\]
by telescoping. Every product of averaging operators in this
expansion is an average over a subgroup of $K_*$. Thus $|K_*|b$
is integral, proving the first assertions. Saturation gives
$L_2(H)\cap mE=mL_2(H)$ and hence \eqref{mod}. A modular point
lift already forces agreement in every common quotient because
distinct basis vectors remain distinct. The last claim follows.
\end{proof}

\begin{proposition}[A simultaneous witness]\label{witness}
Let $R=\Z/m$ for $m\ge2$. A tuple $t$ passes the test modulo $m$
if and only if it preserves every $H$-invariant subgroup of every
$\bigoplus_i M_i$ with $M_i$ a finite left $R[G_i]$-module.
One choice of faithful local actions and one invariant subgroup
meeting each summand trivially suffice for all $t$.
\end{proposition}
\begin{proof}
An integer combination realizing the point masses acts on any such
direct sum as $t$. Invariance gives inclusion and finiteness gives
equality. Conversely let $V_i=R[G_i]$, and let $L$ be the image of
$R[H]$ in $\bigoplus_i V_i$. Preserving $L$ implies the test by
applying $t$ to the tuple of identities. Put $N_i=L\cap V_i$ in
the single summand. This is $G_i$-invariant by surjectivity. In
$M_i=(V_i/N_i)\oplus V_i$ the second copy makes the action faithful.
Use $L/\bigoplus_i N_i$ in the first copies. Its preimage is $L$,
so it gives the same test, and it meets each summand trivially by
construction.
\end{proof}

For abelian $H$, the sum $\sum n_h h$ in $H$ already recovers the
desired tuple. The same proof works modulo any multiple of the
exponent. More generally if $H$ is a $p$-group of class less than
$p$, apply the Lazard correspondence \cite{Laz} to $H$ and its
quotients. The additive Lie rings have the same exponents as the
groups, and the maps induced by projection are additive. Thus
$\sum n_h\log h$ projects to every prescribed $\log t_i$. In
particular the class-two examples at $p=2$ in Theorem~A fall
just outside this range.

\section{Passing from a group to its coordinate quotients}\label{relative}

Let $n\ge3$ and $H<T\le G$ have identical projections on every
proper subset of coordinates. In particular $L_2(H)=L_2(T)$.
An \emph{axis} of $T$ is $A_i=T\cap G_i$ where $G_i$ is viewed
as a single-coordinate subgroup.

\subsection{Translations on the coset space}

Quotient each $G_i$ by $N_i=H\cap G_i$, normal by subdirectness.
This preserves $T/H$, $\Omega(H)$, $\Omega(T)$ and $L_T/L_H$.
Indeed $\prod N_i\le H$, and each difference of two basis vectors
in the same local fiber is a difference of $H$-columns, obtained
by multiplying on one axis. These differences generate the kernel
of the ambient marginal map to the reduced system. The pair tests
are unchanged since both local fibers can vary independently.
Use the same letters for the reduced groups.

We now have $H\cap A_i=1$ and $T=A_iH$ by agreement off $i$.
Each axis acts regularly on the set $T/H$ of left cosets.
Two different axes commute. The centralizer of a regular group
on its set is the opposite regular group, since a commuting
permutation is determined by the image of the identity.
Two other axes therefore both induce this centralizer. They commute
with each other, so it is abelian and equals the original regular
group. All axes induce one regular abelian group $A$, of order
$[T:H]$. Identify them with $A$ and write its operation additively.

Put $B_i=G_i/A_i$, $B=T/\prod A_i\le\prod B_i$,
$D_i=\ker(B\to B_i)$, $B^0=\prod D_i$ and $C=B/B^0$.
The base $B$ has trivial axes, since the other entries of a lift
of a base axis can be cancelled. Conjugation on $A$ factors
through each $B_i$, hence through $C$. This is also the largest
quotient of $T$ read from each individual coordinate, since every
such quotient kills all axes. Write $\sigma$ for the action.

Choose sections $B_i\to G_i$ taking identity to identity, writing
the axis element on the left. Every $b\in B$ lifts to $H$ because $T=A_1H$. Over
$b$, $T$ has all possible axis entries, and $H$ is given by
\begin{equation}\label{offset}
 \sum_i a_i=\alpha(b),\qquad
 \alpha(bb')=\alpha(b)+\sigma(\bar b)\alpha(b')+
                    \sum_i c_i(b_i,b'_i),
\end{equation}
where $\bar b$ is the class in $C$. The local factor sets $c_i$
are defined by $s_i(x)s_i(y)=c_i(x,y)s_i(xy)$ for the chosen
sections $s_i$. Indeed the product of the axes acts by the sum
of the translations. The fiber of $H$ over the identity is its
kernel. Multiplication gives the second formula. In particular
$\sum_i a_i-\alpha(b)$ is the translation taking the origin to
the coset of the tuple.

\subsection{An exact sequence for the marginal lattice}

Write $\Phi_B:\Z[B]\to\bigoplus_i\Z[B_i]$ for the marginal map.
A relation on the base is an element $\lambda=\sum_b\lambda_b[b]$
of $\ker\Phi_B$. Define
\begin{equation}\label{U}
 U=\left\{\sum_b\lambda_b\alpha(b):\lambda\in\ker\Phi_B,\
                      \operatorname{supp}\lambda\subseteq B^0\right\}
       \le A .
\end{equation}
Changing sections adds a sum of coordinate functions to the offset,
which does not affect $U$.

\begin{theorem}\label{relativeformula}
The subgroup $U$ is $C$-invariant and there is an exact sequence
\[
       0\longrightarrow\bigoplus_{c\in C}A/U
        \longrightarrow\Omega(H)\longrightarrow\Omega(B)
        \longrightarrow0 .
\]
The first term identifies with $L_T/L_H$. A point of $T$ over $b$
represents $\sum_i a_i-\alpha(b)$ modulo $U$ in the $\bar b$
summand. In particular $[\T(H)\cap T:H]=|U|$.
\end{theorem}
\begin{proof}
Every coordinate reads $\bar b$, so relations split by fibers over $C$.
For $g\in B$ above $c$, left and right translation by $g$ carry
the relations over the identity bijectively to those over $c$.
By \eqref{offset} their evaluations give respectively $\sigma(c)U$
and $U$. Constant and single-coordinate terms vanish. Thus the
evaluations on each fiber give the same invariant subgroup.

Let $V$ be the kernel of the ambient marginal map forgetting the
axes. Each summand in $V$ is the augmentation-zero lattice on a
fiber of $G_i\to B_i$. Varying a single axis in $T$ shows that
$L_T$ is the full preimage of $L_B$, and the pair relations show
the same for $L_2(T)$ and $L_2(B)$. Hence $\Omega(T)=\Omega(B)$
up to canonical isomorphism, and $L_T/L_H\cong V/(V\cap L_H)$.

Let $D$ be generated by differences of $H$-columns above the same
$b$. On each fiber take the moment $\sum n_a[a]\mapsto\sum n_a a$.
The kernel is generated by second differences
\[
              [a+u+v]-[a+u]-[a+v]+[a].
\]
Indeed modulo those differences $[u]-[0]$ is additive in $u$.
All these differences belong to $D$. Vary the chosen entry by $u$
and $v$, compensating in two distinct other entries, and take
the alternating sum of the four resulting columns. On moments,
$D$ imposes precisely the identification of the copies of $A$
at $(i,b_i)$ and $(j,b_j)$ for every $b$ and $i\ne j$. The connected
components of these identifications are indexed by $C$. Two base
tuples sharing one coordinate differ by an element of a $D_i$,
and such steps generate exactly the fibers of $B\to C$.
Thus $V/D\cong\bigoplus_{c\in C} A$.

Choose one column in $H$ over each $b$. The remaining relations
in $V\cap L_H$ modulo $D$ are the combinations of these columns
indexed by $\ker\Phi_B$. Their moments give $U$ in each component
independently. Subtracting one column over the same base gives
the asserted point formula.
\end{proof}

\begin{example}[A nonsplit sequence]
For a prime $p$, on $n\ge3$ copies of $\Z/p^{e+f}$ let $H$ have sum zero and let
$T$ require only that the sum vanish modulo $p^f$, with $e,f>0$.
For a sum-zero relation with values in any finite abelian group $M$,
the theorem applied with the entire product as enlargement gives
$\Omega\cong M$ by the total moment. Applying it now to $H<T$
gives the nonsplit sequence
$0\to\Z/p^e\to\Z/p^{e+f}\to\Z/p^f\to0$.
Thus divisibility in \eqref{mod} can depend on the whole group.
\end{example}

\paragraph{A nonnormal example.}
Write $S_3=\F_3\rtimes C_2$ with $C_2$ acting by inversion.
In $S_3^4$, let $T$ consist of the tuples $((a_i,h))_i$ with a common
$h$, and let $H$ impose $\sum_i a_i=0$. The sum is a crossed
homomorphism. Conjugating the common reflection by a translation
on just one axis changes the sum from zero to twice the translation,
so $H$ is not normal. Every proper projection agrees with that of
$T$. Here $B=C=C_2$, $A=\F_3$ and the offset vanishes, so $U=0$.
The two fibers give $L_T/L_H\simeq\F_3\oplus\F_3$ even though
$[T:H]=3$.

\subsection{The test on three factors}
Retain the hypothesis that $H<T$ have the same proper projections.
Assume also $T=H^{[2]}$. These two requirements hold for a strict
pairwise enlargement on three coordinates. On four they require
$H^{[3]}=H^{[2]}$. The base is determined by its pairs because the
axis entries vary freely in every pair. The same holds for $B^0$
on its own coordinate images. A pairwise compatible tuple first lifts
to $B$, and any coordinate then forces its class in $C$ to be trivial.
On $B^0$ the action is trivial, and $f=\alpha|_{B^0}$ satisfies
\begin{equation}\label{eq:lowerr}
                     f(xy)-f(x)-f(y)=\sum_i c_i(x_i,y_i).
\end{equation}

\begin{proposition}\label{three}
For $n\le3$, $\T(H)=H$. In all dimensions $\T(H)\le H^{[3]}$.
\end{proposition}
\begin{proof}
Only $n=3$ with $T>H$ needs proof. The $D_i$ meet pairwise
trivially because $B$ has no axes. Being normal, they commute.
If $d_1=d_2d_3$ with $d_i\in D_i$, the first entry of $d_2$
together with two identities passes every pair test, using $d_2$
and $d_3^{-1}$. It is therefore trivial, forcing $d_2=1$ and
then $d_1=d_3=1$. Thus $B^0=D_1\times D_2\times D_3$.
Coordinate $i$ recovers the two factors other than $d_i$,
since its kernel on $B^0$ is $D_i$. The normalized factor sets in
\eqref{eq:lowerr} vanish if either input is the identity, so
\begin{align*}
 f(d_1d_2d_3)={}&\sum_i f(d_i)+c_3((d_1)_3,(d_2)_3)\\
 &+c_1((d_2)_1,(d_3)_1)+c_2((d_1)_2,(d_3)_2).
\end{align*}
Every term is visible in a single coordinate. Hence $U=0$. Theorem~\ref{relativeformula} gives the result.
Projecting an integer lift to every triple proves the last assertion.
\end{proof}

\section{Complete failure on five coordinates}\label{stars}

A single star has the same sum-zero constraint as the flows studied
in group-based models \cite{MV}. Here we prescribe a marginal on
each entire star of one complete graph and require a common lift.
This includes marginals that do not come from points.

\subsection{Star marginals of flows}
For a finite abelian group $M$ and $r\ge4$, put a value
$x_{ij}=-x_{ji}\in M$ on each directed edge of the complete graph $K_r$,
subject to $\sum_{j\ne i}x_{ij}=0$ at each vertex. Observe the full
star at each vertex, using the outgoing signs. Denote the group of
these tuples of stars by $B_r(M)$. It is determined by pairs, since
neighboring stars must agree up to sign on their common edge.

\begin{theorem}\label{flow}
For these star observations
\[
 \Omega(B_r(M))\cong
 \begin{cases}
 \bigwedge^2_{\Z}M & r=4,\\
 0 & r\ge5 .
 \end{cases}
\]
\end{theorem}
\begin{proof}
Each star of sum zero occurs, and two occur together precisely
when they give opposite outgoing values on the common edge. Indeed the remaining vertices
require prescribed divergences of total zero, which can be supplied
on a tree. Hence pairwise consistency means equal total masses and
agreement on individual edges after reversing one of the two signs.

Write $m=r-1$. Orient the edges of $K_m$ arbitrarily and take their
values as independent parameters. They determine the edges incident
to $r$. Each of the first $m$ stars is equivalent to the sublist of
free parameters at that vertex. Use $\Z[M]=\Z[0]\oplus\ker\ev$,
where $\ev$ adds the coefficients. In the tensor product over free
edges, projection onto a star keeps exactly the summands whose
$\ker\ev$ factors all lie on that star. Two stars share just the
empty and common-edge summands. Assign each specified summand once
and the others zero. This lifts the first $m$ marginals integrally.

The remaining error on the last star lies in the kernel $Y$ of
the individual slot marginals on
\[
             W=\{x\in M^m:\textstyle\sum_i x_i=0\}.
\]
Every such error is possible by setting the first $m$ marginals
equal to zero. Thus $\Omega=Y/N$, where $N$ is the last-star image
of changes preserving all earlier marginals. We determine the
characters of this quotient with values in $D=\Q/\Z$.
By divisibility, functions $F:W\to D$ killing $N$ represent all
these characters. Two represent the same character precisely when
their difference is a sum of single-slot functions, by extending
from the image of the slot marginal map.

\smallskip\noindent\emph{At least five vertices.}
Varying free edge $ij$ changes the last star in direction
$u(e_i-e_j)$, up to orientation. Thus $N$ contains all translated
rectangles on two disjoint edges. Indeed every translation lifts
since the map from the free edges onto $W$ is surjective, and
no earlier star sees both directions. Write $x_m=-t$ where
$t=\sum_{i<m} x_i$ and let $\Delta_i(u)$ be forward difference by
$u$ in free slot $i$. For each $F$ killing $N$,
$\Delta_i(u)F$ depends only on $x_i,t$. Indeed it is unchanged
by every transfer between two remaining free slots, using edge
$im$ and the edge of transfer. For $i\ne j$ the mixed difference
therefore depends only on $t$, since at fixed $t$ the slots $i,j$
vary independently. Keeping $i$ fixed we can change $j$, and
conversely. There are at least three free slots, so the common
value $K(u,v,t)$ is independent of the ordered pair and symmetric
in $u,v$.

Put $c(u,v)=K(u,v,0)$. Splitting the first difference at $t$
gives $K(u,v,t)=c(t+u,v)-c(t,v)$. Splitting the second instead
gives $K(u,v,t)=c(u,t+v)-c(u,t)$. Consequently
\[
 c(u+v,w)-c(v,w)=K(u,w,v)=c(u,v+w)-c(u,v).
\]
This is the normalized cocycle identity. Since $c$ is symmetric
its extension of $M$ by $D$ is abelian and splits by divisibility.
Thus $c(u,v)=\phi(u+v)-\phi(u)-\phi(v)$, and the formula for
$K(u,v,t)$ shows that $F-\phi(t)$ has zero mixed differences.
It is a sum of single-slot functions by telescoping. Hence
every character vanishes.

\smallskip\noindent\emph{Four vertices.}
Here $W$ is parametrized by $(x,y,-x-y)$. The kernel of the
first three projections is exactly the tensor product of the three
augmentation ideals on the free triangle. Its image $N$ is generated
by translated third differences in directions $(u,0),(0,v),(w,-w)$,
since the free triangle maps onto $W$. Thus $\Delta_1(u)\Delta_2(v)F$
depends only on $x+y$. Calling this value $K(u,v,x+y)$ gives the
same cocycle identity as above, without the symmetry conclusion.
The cocycle is
\[
               c(u,v)=F(u,v)-F(u,0)-F(0,v)+F(0,0).
\]
Conversely any normalized cocycle taken as $F$ has mixed difference
$c(x+y+u,v)-c(x+y,v)$. The normalization defining $c$ removes
functions of $x$ or $y$ alone. A function of the last slot, written as
$\phi(x+y)$ with $\phi(0)=0$, contributes precisely the coboundary
$\phi(x+y)-\phi(x)-\phi(y)$. Thus the character group is $H^2(M,D)$ with trivial action. Taking commutators
identifies this group with $\Hom(\bigwedge^2 M,D)$. The kernel
consists of split abelian extensions, and any alternating pairing
is the skew part of a biadditive map obtained by taking the strict
upper triangle on cyclic generators. Finite duality gives the claim.
\end{proof}

For example $M=\Z/4$ and $M=\F_2^2$ give the same number of
flows on $K_4$. Their obstruction groups have orders one and two,
respectively. Both groups of star tuples are determined by pairs.
For the second group, take basis vectors $e,f$ and place
\[
        [e,f]-[f,e]-[e,0]-[0,f]+[f,0]+[0,e]
\]
at the last star, with zero elsewhere. All three slot marginals
vanish, but the cocycle $(x,y)\mapsto x_1y_2/2$ in $\Q/\Z$ takes
value $1/2$ on the displayed vector. This exhibits a nonzero
obstruction even when no point is missing.

\subsection{A binary extension}

We prove the assertion of Theorem~A for $n\ge5$. Begin with one
copy of $B_5(\F_2)$, identified with the space $V$ of even subgraphs
of $K_5$. Denote the four bits at $i$ by $x_i\in U_i$, an even
vector indexed by the other vertices. On $U_i\times\F_2$ put
\[
 (u,z)(v,w)=(u+v,z+w+c_i(u,v)),\qquad
 c_i(u,v)=\sum_{\substack{a<b\\a,b\ne i}}u_a v_b+\sum_{a>i}u_av_a .
\]
Bilinearity gives associativity. The commutator is the dot product
on $U_i$, nonzero on two pairs meeting in one index. Every square belongs
to the central copy of $\F_2$. The nonzero commutator rules out
exponent two. Thus each of these groups has class two and exponent four.

Take $T$ to have the five stars and $n$ arbitrary central bits
$z_i$, with coordinates beyond the fifth recording just a bit. Set
$c(x,y)=\sum_{i=1}^5 c_i(x_i,y_i)$. This form is alternating.
Indeed for vertex degrees $m_i$ of an even subgraph $x$,
\[
 c(x,x)=\sum_i\binom{m_i}{2}+|E(x)|
       \equiv\sum_i m_i/2+|E(x)|\equiv0\pmod2 .
\]
Choose any quadratic refinement $q$ of $c$, obtained for instance by
using its strict upper triangle in a basis. Set
\[
                  H=\{(x,z)\in T:\textstyle\sum_i z_i=q(x)\}.
\]
The difference is a surjective homomorphism, and one missing bit
can enforce the equation. Thus $H$ has the same proper projections
as $T$, which is determined by pairs. It is subdirect, of class
two and exponent four. For $n=5$, $|H|=1024$ and $|T|=2048$.

It remains to compute $U$ in \eqref{U}. The six triangles $ij5$
for $1\le i<j\le4$ form a basis, paired by opposite free edges as
\[
 (a,a')=(125,345),\quad(b,b')=(135,245),\quad(c_0,c'_0)=(145,235).
\]
Each misses a vertex, so the star kernels generate $V$ and $C=1$.
Write $R_{u,v}(w)=[w]-[w+u]-[w+v]+[w+u+v]$. The signed vector
\begin{equation}\label{trade}
             R_{a,a'}(0)+R_{b,b'}(a)-R_{c_0,c'_0}(0)
\end{equation}
has zero marginals. The first four stars see at most one direction
of each rectangle. On the fifth, put $S_y=[y]+[y+\mathbf1]$ using
the projected vectors. The image is
$(S_0-S_a)+(S_a-S_{c_0})-(S_0-S_{c_0})=0$,
since the fifth star sees $a+b=c'_0$ and $S_{c'_0}=S_{c_0}$.
Yet evaluation on $q$ gives
$c(a,a')+c(b,b')-c(c_0,c'_0)=0+1-0=1$
because the ordered pairs counted in $c_5$ number $4,3,2$,
respectively. Hence $U=\F_2$.

\paragraph{A point lift with seven terms.}
For $n=5$ choose the linear part of $q$ so that
$q(b)=c(a,b)$, $q(b')=c(a,b')$ and $q$ vanishes on the four
other basis vectors. Write $[x]_0$ for the basis element of the
tuple with base $x$ and zero central entries. The tuple over
$a+b+b'$ is missing because $q(a+b+b')=c(b,b')=1$.
Expanding \eqref{trade} and moving the other terms to the opposite
side gives a lift of its point masses in $\Z[H]$,
\[
 [a']_0+[a+b]_0+[a+b']_0+[c_0+c'_0]_0
       -[a+a']_0-[c_0]_0-[c'_0]_0 .
\]
Each of these seven base vectors has $q$-value zero.

\paragraph{Larger indices and more coordinates.}
For $d$ copies grouped by coordinate the base is $B_5(\F_2^d)$
with any extra base coordinates trivial. These add only prescribed
total masses. The axes are copies of $\F_2^d$. Using \eqref{trade}
in one copy at a time, fixing the rest at zero, now gives
$U=\F_2^d$. Theorems~\ref{flow} and~\ref{relativeformula} give
$\Omega(H)=0$ and $L_H=L_T$. This proves all the stated claims
on five or more coordinates.

\section{Reduction of the four-coordinate problem}\label{reduction}
Assume $T=H^{[2]}=H^{[3]}>H$ on four coordinates.
We will prove $U\subseteq A[2]\cap2A$. To compute $U$ we may work
on $B^0$ by \eqref{U}. It is generated by its four coordinate kernels,
is determined by pairs, and has no nontrivial axis. In the next
two lemmas we use $B$ for the current group on its coordinate images,
$D_i$ for its coordinate kernels and $f$ for a function into an
abelian group satisfying \eqref{eq:lowerr}. We allow arbitrary error
functions $c_i$. This matters because the reduction can destroy
the cocycle property.

\begin{lemma}[Elimination of a subgroup on two coordinates]\label{lem:lowelim}
Let $B$ be a subdirect group on four coordinates, determined by pairs and without nontrivial axes. Suppose $f$ satisfies \eqref{eq:lowerr} for functions $c_i$, which need not be cocycles. For $M=D_1\cap D_2$ pass to $B'=B/M$ with the coordinate groups $B'_i=B_i/\pi_i M$. Then $B'$ is again subdirect, determined by pairs and without nontrivial axes. There is a section $s:B'\to B$ given by coordinatewise functions, such that $f'=f\circ s$ satisfies \eqref{eq:lowerr} for new functions and $f-f'\circ\pi$ is a sum of coordinate functions, where $\pi:B\to B'$ is the quotient.
\end{lemma}
\begin{proof}
Write $E=B/(D_3D_4)$ for the common quotient of coordinates 3 and 4. The map from $M$ to $E$ is injective. Indeed if $m$ maps to the identity, its third entry alone is pairwise consistent with all other entries trivial. Pairwise determination and the absence of axes make it trivial, and similarly for the fourth. Write $N$ for the image of $M$ in $E$.

A tuple in the quotient product passing every pair test lifts to a tuple in $B$. Choose representatives and adjust the third entry by $\pi_3M$ to make its image in $E$ equal to that of the fourth. All other pair tests hold for arbitrary representatives since the two varying entries can be adjusted separately on such pairs. Pairwise determination now applies.

The kernel of the map from $B$ to the quotient product is $M$, since the first two entries must be trivial. A hypothetical axis in coordinate 3 or 4 can be lifted and the other varying entry cancelled using $M$, giving an axis of $B$.

For an axis in coordinate 1 or 2, the third and fourth entries of a lift belong to the images of $M$ and agree in $E$, so a single element of $M$ cancels both.

Choose representatives for $E/N$ in $E$ taking the identity to the identity. Each third and fourth entry in the quotient has a unique lift whose image is the chosen representative. This gives $s$. In $x=m s(\pi x)$ the element $m$ depends only on the common image of $x$ in $E$, hence can be read from either of the last two entries. Expanding $f(x)$ proves the assertion about coordinate functions. 
Write $s_i$ for the coordinate sections. Similarly
$s(x')s(y')=m' s(x'y')$ with $m'$ depending only on the two common
images in $E/N$. Expanding both sides gives
\begin{align*}
 f'(x'y')-f'(x')-f'(y')={}&
 \sum_i c_i\big(s_i(x'_i),s_i(y'_i)\big)-f(m')\\
 &-\sum_i c_i\big(\pi_i m',s_i(x'_iy'_i)\big).
\end{align*}
The term $f(m')$ can be assigned to coordinate 3. For $i=1,2$
we have $\pi_i m'=1$, and for $i=3,4$ the value of $m'$ is already
visible in coordinate $i$. This proves \eqref{eq:lowerr} for $f'$
without assuming the new error functions are cocycles.
\end{proof}

\begin{lemma}[Reduction for pairwise disjoint kernels]\label{lem:lowabel}
Suppose $B=\prod_iD_i$ and $D_i\cap D_j=1$ for distinct indices, on four coordinates. There is an abelian subgroup $Z$ with $C_i=Z\cap D_i$ such that the evaluation of $f$ on every zero-marginal integral relation equals the evaluation of $f|_Z$ on a zero-marginal integral relation for $Z\to\prod_i Z/C_i$. The cocycles, when present, restrict to genuine cocycles on these quotient groups.
\end{lemma}
\begin{proof}
The distinct normal subgroups $D_i$ commute. Write $N$ for the kernel of multiplication $\prod_i^{\rm ext}D_i\to B$, using an external direct product in the domain. Each projection $C_i$ of $N$ lies in the center of $D_i$, since its elements are products of elements of the other factors. Put $Z=\prod_i C_i\le B$. We have $C_i=Z\cap D_i$ by the definition of $N$.

Choose sections of each $D_i/C_i$, writing their values as $s_i(x_i)$. Every element has a unique form $(\prod_i s_i(x_i))z$ with $z\in Z$ because $B/Z=\prod_i^{\rm ext}(D_i/C_i)$. Its $i$th original coordinate is equivalent, as data, to $((x_j)_{j\ne i},zC_i)$.

In expanding \eqref{eq:lowerr}, each $f(s_j(x_j))$ is visible from any coordinate other than $j$, and every error term indexed by $i$ is visible from coordinate $i$. Thus only $f(z)$ remains after evaluating on a relation. Pushing the relation to $Z$ gives zero marginal on every $Z/C_i$, proving the claim.
\end{proof}

A function that is a sum of coordinate functions evaluates to zero
on every relation. The first lemma therefore preserves the evaluation
after pushing a relation to the quotient. Iterate it while some pair
of kernels has nontrivial intersection. The order decreases, and the
new kernels still generate the group since they contain the images
of the old ones. The second lemma leaves
a finite abelian group $Z$ generated by four subgroups $C_i$ meeting
pairwise trivially. For
\begin{equation}\label{kernel}
 V=\bigoplus_i C_i,\quad P=\ker(V\xrightarrow{\ \sum\ }Z),
 \qquad P_i=\ker(P\to C_i)
\end{equation}
each $P\to C_i$ is onto by the construction of the $C_i$ as projections
of the relations among the $D_i$. The remaining function on $Z$
satisfies
\begin{equation}\label{local}
 f(x+y)-f(x)-f(y)=\sum_i c_i(x+C_i,y+C_i).
\end{equation}
We need to understand its values on simultaneous zero-marginal
relations for $Z\to Z/C_i$.

\section{Alternating extension on four subspaces}\label{extension}

The next result supplies the characteristic-two step in the descent
of \eqref{local}. An alternating form vanishes on the diagonal.
On each of four subspaces the given form is alternating. We seek one
alternating form that preserves all four restrictions.

\begin{theorem}[Alternating extension on four subspaces]\label{th:extension}
Let $V$ be a finite-dimensional vector space over a field of characteristic two, and let $b$ be a bilinear form on $V$. Suppose that $b$ restricts to an alternating form on each of four subspaces $W_1,W_2,W_3,W_4$. There exists a single alternating form on $V$ agreeing with $b$ on each $W_i\times W_i$.
\end{theorem}

\begin{proof}
Put $q(v)=b(v,v)$ and $B=b+b^t$. We call a subspace singular if $q$ vanishes on it. In particular $B$ vanishes on pairs from any one such subspace. Regard a bivector $u\wedge v$ as the alternating map $V^*\to V$ with matrix $uv^t+vu^t$. Its extension by linearity identifies $\bigwedge^2 V$ with the alternating matrices. The support of a bivector $L$ is its image as a map, and $L$ belongs to the second exterior power of that image, as is seen by choosing a basis of the image first.

Take $M_i\in\bigwedge^2 W_i$ with $\sum_i M_i=0$. Write $a_i$ for the evaluation of $b|_{W_i}$ on $M_i$. It suffices to prove $\sum_i a_i=0$. Indeed this ensures a well-defined linear functional on $\sum_i\bigwedge^2 W_i$ which extends to $\bigwedge^2 V$.

\textit{Simultaneous decomposition.}
Put $M=M_1+M_2=M_3+M_4$ and $T=MB$. We have $M_iBM_i=0$. If $M=M_i+M_j$, both sides of the next identity reduce to $M_iBM_jBM_i$. Thus
\[
                         T^2M_i=M_i(T^2)^t .
\]
Use the Fitting decomposition $V=V_0\oplus V_*$ into the nilpotent and invertible parts of $T$. Each $M_i$ is block diagonal for this decomposition, since it intertwines the squares on the dual and original spaces. The support of each block is contained in $W_i$ because the entire image is. Also $BT=T^tB$, so the two summands are orthogonal for $B$. We may therefore treat the two cases separately, restricting $b$ to each summand and replacing the $W_i$ by the supports of the respective blocks.

\textit{The invertible case.}
Write $X=\operatorname{im}M_1$, $Y=\operatorname{im}M_2$. Since $T$ is invertible, $B$ is nonsingular and $X+Y=V$. The two spaces are singular, so $X\cap Y$ is orthogonal to their sum and is zero. Replace $b$ by
\[
       b_0((x,y),(x',y'))=x^t R y',\qquad R=B|_{X\times Y}
\]
in bases of $X,Y$. This preserves $q$ and changes $b$ by an alternating form on $V$, whose evaluations on the $M_i$ sum to zero. Now $a_1=a_2=0$. The upper-right blocks of $M_3$ and $M_4$ coincide, say with common value $D_0$, since $M$ is block diagonal on $X\oplus Y$.

For $j=3,4$ choose a decomposition of $M_j$ into wedges of consecutive pairs of columns of $\binom{P}{Q}$ in its support. Then $D_0=PJQ^t$ for the block diagonal matrix $J$ with exchange blocks of order two. The matrix $K=P^t RQ$ is alternating because the support is singular. We have
\[
 \det(I+tD_0R^t)=\det(J+tK),\qquad a_j=\sum_h K_{2h-1,2h}.
\]
The determinant identity follows from $\det(I+UV)=\det(I+VU)$
and $\det J=1$. For an alternating matrix in characteristic two,
its determinant is the square of the sum of the products over perfect
matchings. Indeed permutations with a cycle of length at least three
cancel on reversing the first such cycle, and fixed points give zero.
In the matching sum for $J+tK$ a linear term can change just one
of the prescribed pairs of $J$. Thus $a_j$ is the linear coefficient
in the unique polynomial square root on the left. This root is
independent of $j$, so $a_3=a_4$.

\textit{The nilpotent case.}
In the Clifford algebra of $q$, write $\widehat v$ for the image of $v$, so that
$\widehat v^2=q(v)1$ and $\widehat u\widehat v+\widehat v\widehat u=B(u,v)1$. The algebra is nonzero even if $q$ is degenerate. For example, on the exterior algebra take the operator of exterior multiplication by $v$ plus contraction with $b(v,-)$, whose square is $q(v)$ times the identity. There is a linear map
\[
       \Phi:\bigwedge^2V\longrightarrow\operatorname{Cl}(V,q),\qquad
       u\wedge v\longmapsto\widehat u\widehat v+b(u,v)1
\]
because the formula is alternating. On a singular subspace the assignment $u\wedge v\mapsto\widehat u\widehat v$ already makes sense. Denote the latter lift of $M_i$ by $L_i$. Thus $L_i=\Phi(M_i)+a_i1$.

We claim $L_1+L_2$ is nilpotent whenever $(M_1+M_2)B$ is nilpotent. The assertion concerns only the subspace $U=\operatorname{im}M_1+\operatorname{im}M_2$. The endomorphism preserves $U$ and restricts to the same formula for $B|_U$. We prove the claim in $\operatorname{Cl}(U,q|_U)$, which maps naturally to the ambient algebra. Induct on $\dim U$, with the zero case immediate.

If $B|_U$ is nonsingular, the two singular supports are complementary in $U$, as above. On each support its bivector induces an isomorphism from the dual of the support to the support. Hence $M_1+M_2$ is invertible from $U^*$ to $U$, contradicting nilpotence for $U\ne0$.

Otherwise the radical $R_0$ of $B|_U$ is nonzero. For $x+y\in R_0$ in the sum of the two supports, testing against the first support shows $y$ is orthogonal to it, and the second shows the corresponding assertion for $x$. Thus both terms belong to $R_0$ and $q(x+y)=0$. The form descends to $U/R_0$, and the induced endomorphism is still nilpotent.

The quotient of the Clifford algebra by the ideal generated by $R_0$ is the Clifford algebra of this quotient space, directly by the defining relations. The ideal is nilpotent since it is generated by $\dim R_0$ central square-zero elements. In the quotient the two projected bivectors are still supported
on singular subspaces. Apply induction on the sum of their supports,
whose dimension is at most $\dim U-\dim R_0$, to deduce nilpotence
of the image of $L_1+L_2$. This proves the claim.

The same holds for $L_3+L_4$. Their sum is $(\sum_i a_i)1$ by linearity of $\Phi$. Two nilpotent elements cannot sum to a nonzero scalar multiple of the identity, since a nonzero scalar minus a nilpotent element is invertible. This proves $\sum_i a_i=0$ and completes the extension argument.
\end{proof}

\begin{example}[Sharpness of the four-subspace bound]\label{ex:pentagram}
The bound in Theorem~\ref{th:extension} is sharp over $\mathbb F_2$. The configuration comes from the five contexts of Mermin's pentagram, in binary Pauli coordinates. For the geometry of this configuration see Saniga and L\'evay
\cite{SL}. Its intersection graph is $K_5$, as in Arkhipov's
characterization of magic arrangements \cite{Ark}. Here we check
directly that the five restrictions of one bilinear form have no
common alternating extension.

On $\mathbb F_2^3\oplus\mathbb F_2^3$ let $X_i=(e_i,0)$, $Z_i=(0,e_i)$ and $b((x,z),(x',z'))=x\cdot z'$. Use the subspaces spanned by the respective triples
\[
 (X_1,X_2,X_3),\quad (X_1,Z_2,Z_3),\quad
 (Z_1,X_2,Z_3),\quad (Z_1,Z_2,X_3).
\]
Let $s_0,s_1,s_2,s_3$ be the four triple sums in this order. The fifth subspace is their span. The first four restrictions of $b$ are zero. On the fifth space each $b(s_i,s_i)=0$, and $b(s_i,s_j)=b(s_j,s_i)$, with value zero if $i=0$ and one if $1\le i<j\le3$. Thus all five restrictions are alternating.

An alternating extension must vanish on all basis pairs except possibly $(X_i,Z_i)$ and their reverses. Write $t_i$ for these three values. Evaluating on $(s_0,s_1)$ and $(s_0,s_2)$ gives $t_2+t_3=t_1+t_3=0$. But $(s_1,s_2)$ requires $t_1+t_2=1$, a contradiction.
\end{example}

\section{Descent of coordinate functions}\label{descent}

Use the abelian data in \eqref{kernel}. Call a function on $Z$
\emph{decomposable} if it is a sum of functions of $z+C_i$.
For values in $D=\Q/\Z$ this is equivalent to vanishing on every
integral relation of the four marginals. Indeed a function annihilating
the relations descends to a character of the column lattice, which
extends by divisibility to the ambient free abelian group.

\begin{theorem}\label{descentthm}
Suppose $f$ satisfies \eqref{local}, with arbitrary error functions.
\begin{enumerate}
\item For $D$-valued data, $2f$ is decomposable.
\item For $\F_2$-valued data, $f$ becomes decomposable after
embedding $\F_2$ in $D$ by $1\mapsto 1/2$.
\end{enumerate}
\end{theorem}

Part (i) will give $2U=0$ by applying all characters of $A$.
Part (ii) will give $U\subseteq 2A$ by applying all characters of
$A/2A$. We prove the two statements using the same obstruction class.

\subsection{The obstruction class}
We use ordinary group cohomology, normalized inhomogeneous cochains
and the usual connecting maps \cite{Brown}. Write $\partial$ for
the cochain differential. The coefficient group $R=D$ or $\F_2$
has trivial action. With $I=\{1,2,3,4\}$ put
\[
 M_j(R)=\bigoplus_{\substack{S\subseteq I\\|S|=j}}
       \Map\left(\prod_{i\notin S}C_i,R\right).
\]
Use the alternating boundary on the missing indices $S$, pulling
back functions to ignore the newly available variable. Translation
of the arguments by the negatives of the components of $P$ gives
a $P$-action. The complex
\[
 0\longrightarrow R=M_4\longrightarrow M_3\longrightarrow M_2
                  \longrightarrow M_1\longrightarrow M_0
\]
is exact except possibly at $M_0$. Indeed inclusion-exclusion at
zero decomposes functions into terms on subsets of variables,
each vanishing if one of its own variables is zero. For each proper
subset the resulting complex is the augmented simplex complex on
the complement.

Write $E_j=\im(M_j\to M_{j-1})$, with $E_4=R$. Thus
\begin{equation}\label{seq}
 0\longrightarrow E_{j+1}\longrightarrow M_j\longrightarrow E_j
                  \longrightarrow0\qquad (1\le j\le3).
\end{equation}
In the summand indexed by $S$, invariants are functions on
$Z/\sum_{i\in S}C_i$. The actions on the domains in $M_1,M_2$
are free, since a relation supported in two slots is zero.
These modules are acyclic in positive degrees by Shapiro's lemma.
On the domains in $M_3$ the actions are transitive with stabilizers
$P_i$. Hence
\begin{equation}\label{shapiro}
 H^a(P,M_3(R))=\bigoplus_i H^a(P_i,R).
\end{equation}
Here the maps restrict to the stabilizer and evaluate at zero.
Choose signs on the summands of $M_3$ so the injection
$\iota:R\to M_3$ is the diagonal constant map.

The pullback $\widetilde f$ of $f$ to $V$ belongs to $E_1^P$.
To see this, expand $f(\sum x_i)$ by adding the four terms successively.
Each $f(x_i)$ ignores three variables and the error indexed by $j$
ignores $x_j$. The first two connecting maps of \eqref{seq} give
\[
 E_1^P\longrightarrow H^1(P,E_2)
                 \xrightarrow{\ \sim\ }H^2(P,E_3).
\]
Write $u(f)$ for the resulting class. It vanishes exactly when
$\widetilde f$ comes from $M_1^P$, equivalently when $f$ is
decomposable over $R$.

Double all data, replacing $P,C_i,Z$ by $P^2,C_i^2,Z^2$.
Write $\Delta=m^*-p_1^*-p_2^*$ for pullback by addition minus
pullbacks by the projections. Each pullback uses the indicated map
on group arguments and on the inputs of functions. It commutes with
the alternating boundary, with evaluation at zero in \eqref{shapiro},
and with the connecting maps, since cochains can be lifted before
taking their differentials. Equation \eqref{local} says that
$\Delta f$ is decomposable on the doubled data. In particular
\[
                \Delta u(f)=0 .
\]
Thus the image of $u(f)$ in $H^3(P,R)$ from \eqref{seq} for $j=3$
is primitive, meaning that its $\Delta$ is zero.

\subsection{Primitive classes and a transposition}
\begin{lemma}\label{primitive}
For a finite abelian group $P$, a primitive class of degree three
vanishes over $\F_2$ and is killed by two over $D$.
\end{lemma}
\begin{proof}
A primitive class on a direct sum is the sum of pullbacks of its
restrictions to the summands. Apply the defining identity repeatedly
to the sum of the projection-inclusion endomorphisms. It therefore
suffices to treat a cyclic group of order $a$ with generator $g$.

Over $\F_2$ only even $a$ matters. The periodic resolution gives
dimension one in each degree. Write $x$ for the reduction character
and $y$ for the carry cocycle $\lfloor(s+t)/a\rfloor\bmod2$ on
standard representatives. Both classes are primitive. For $y$ this
follows by adding lifts in the abelian extension
$\Z/(2a)\to\Z/a$, which identifies the pullback along addition
with the sum of the two extension classes. The product $xy$ evaluates
to one on the normalized bar cycle
$\sum_{s=0}^{a-1}[g\mid g^s\mid g]$ whose boundary telescopes.
Its reduced coproduct is $x\otimes y+y\otimes x$, nonzero by
the K\"unneth formula.

Over $D$, inversion acts as the identity in degree three.
In the periodic resolution with differentials $g-1$ and the norm,
a semilinear lift of inversion has multipliers
$1,-g^{-1},-1,g^{-1}$ in degrees zero through three, as direct
substitution shows. The last multiplier acts trivially on $D$.
Inversion negates a primitive class by pullback along $x\mapsto(x,-x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{descentthm}(i)]
Lift a normalized cocycle for $u(f)$ to a two-cochain $z$ in
$M_3(D)$. Then $\partial z=\iota\zeta$ for a primitive class
$[\zeta]\in H^3(P,D)$. By Lemma~\ref{primitive}, $2\zeta=\partial a$ for a normalized
cochain $a$. Choose a normalized cochain $a_0$ pointwise with
$2a_0=a$. Replacing $z$ by $z-\iota a_0$ replaces $\zeta$ by
$\zeta-\partial a_0$, so we may assume $2\zeta=0$ as a cochain.

Let $\pi:M_3\to E_3$ denote the quotient, also on the doubled
system. Since $\Delta u(f)=0$, the cocycle $\Delta(\pi z)$ is a
coboundary. Lift a normalized one-cochain with that coboundary to
$r$ in the doubled $M_3$. Then $\Delta z-\partial r$ takes values
in $\ker\pi=\iota D$, so there is a scalar two-cochain $V'$ with
\[
      \Delta z-\partial r=\iota V',\qquad \partial V'=\Delta\zeta .
\]
Let $\tau$ interchange the factors of $P^2$. Then
$w=V'+\tau^*V'$ is a two-cocycle, since
$\partial w=2\Delta\zeta=0$. Its commutator on the two axes
\[
 b(x,y)=w((x,0),(0,y))-w((0,y),(x,0))
\]
is biadditive. When $y=x$, interchanging the factors swaps the two
ordered pairs of arguments. Hence $\tau^*w=w$ gives $b(x,x)=0$
without dividing by two.

Let $t_i$ be the restriction of the $i$th component of $z$ to $P_i$,
evaluated at zero. Evaluation at zero commutes with the cochain
differential after restriction to the stabilizer $P_i^2$ on the
doubled system. Thus $V'|_{P_i^2}$ differs from $\Delta t_i$
by a scalar coboundary. Such coboundaries are symmetric in their
two group arguments. Since $\tau^*\Delta t_i=\Delta t_i$,
\[
 b(x,y)=2(t_i(x,y)-t_i(y,x))\qquad(x,y\in P_i).
\]
Now $2z$ is a cocycle, with Shapiro components $2t_i$.
The commutator identification
$H^2(P,D)=\Hom(\bigwedge^2 P,D)$ proved in Section~\ref{stars}
shows that these components come from the single class defined by
$b$. Exactness of \eqref{seq} gives $2u(f)=0$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{descentthm}(ii)]
Here the degree-three class vanishes by Lemma~\ref{primitive}.
Thus $u(f)$ is represented via \eqref{shapiro} by
$u_i\in H^2(P_i,\F_2)$, modulo restrictions from $P$.
By $\Delta u(f)=0$ and exactness on the doubled data, there exists
$w\in H^2(P^2,\F_2)$ restricting to $\Delta u_i$ on every $P_i^2$.
Its commutator on the two axes gives a biadditive form $b$ on $P$
whose restrictions to $P_i$ are the alternating commutators of
$u_i$. Indeed the two projection terms contribute zero across axes.

The form factors through $P/2P$ and is alternating on the four
images of the $P_i$. We use the images here because a map
$P_i/2P_i\to P/2P$ need not be injective. By Theorem~\ref{th:extension} these restrictions
admit a simultaneous alternating extension. Pull it back to $P$
and include its values in $D$. The resulting class in $H^2(P,D)$
restricts to the images of all $u_i$. Thus the image of $u(f)$
over $D$ vanishes. Naturality in the coefficients finishes the proof.
\end{proof}

\begin{corollary}\label{necessary}
In Theorem~B, $U\subseteq A[2]\cap2A$. On at most four coordinates,
$\T(H)=H^{[2]}$ implies $H=H^{[2]}$.
\end{corollary}
\begin{proof}
Apply Section~\ref{reduction} and Theorem~\ref{descentthm} to
$\alpha|_{B^0}$ composed first with each character $A\to D$ and
then with each homomorphism $A\to\F_2$. These give $2U=0$ and
$U\subseteq 2A$, respectively. If $\T(H)=H^{[2]}$ then
$H^{[2]}=H^{[3]}$ by Proposition~\ref{three}. A strict enlargement
on four coordinates would have $A=U$ by Theorem~\ref{relativeformula},
impossible since $A=2A$ and $2A=0$ would imply $A=0$.
\end{proof}

\section{Realization on four coordinates}\label{real}
We construct a scalar example over $\Z/4$ in two stages. First
we produce a relation giving a nonzero evaluation. Then we enlarge
the base so that it can be recovered from pairs, without losing
the evaluation. The last step incorporates an arbitrary action. Throughout this
section the letter $r$ denotes a matrix size. There are always four
coordinate groups.
\subsection{A scalar example}
\begin{proposition}\label{th:fourpoint}
There is a subdirect group $H$ of class two and exponent eight
on four coordinates with
\[
      H<\T(H)<T=H^{[3]}<H^{[2]},\qquad [T:\T(H)]=[\T(H):H]=2 .
\]
\end{proposition}
\begin{proof}

Put $R=\mathbb Z/4\mathbb Z$ and use column vectors throughout. The construction needs a pairing matrix $P$ and two invertible alternating matrices $L_3,L_4$ of size $r$ over $R$. We require $L_3-L_4$ invertible, $PL_j$ alternating, and
\begin{equation}\label{eq:fourmatrix}
 h_3=0,\qquad h_4=2,\qquad
 h_j=\sum_{a<b} (L_j^{-1})_{ab}(PL_j)_{ab}.
\end{equation}
Here alternating includes the zero-diagonal condition. We first give an explicit certificate for these data, then use the difference of the two sums to evaluate $f$ on a zero-marginal relation.

\paragraph{Matrix certificate.}
Write $E^{(m)}_{ab}=e_ae_b^t-e_be_a^t$ with indices starting at one. Set $A=E^{(3)}_{12}$, $B=E^{(3)}_{13}$, $C=E^{(3)}_{23}$ and use $3\times3$ blocks in
\[
 J=\begin{pmatrix}0&0&0&I\\0&A&B&0\\0&B&C&0\\-I&0&0&0\end{pmatrix},
\quad
 X_0=\begin{pmatrix}I&0&0&0\\I&I&0&0\\0&0&I&0\\0&A&B&I\end{pmatrix},
\quad
 Y_0=\begin{pmatrix}0&0&0&0\\0&0&0&0\\I&0&0&0\\0&B&C&0\end{pmatrix}.
\]
With $E_{ab}=E^{(12)}_{ab}$ put
\[
 X=X_0+2J^{-1}(E_{5,12}+E_{8,11}),\qquad
 Y=Y_0+2J^{-1}(E_{5,11}+E_{8,10}).
\]
The following small matrix checks are given with their intermediate products. Both $D=J,JX$ have determinant one modulo four. In both cases $D$ and $DY$ are alternating. For $D=J$ every product $(D^{-1})_{ab}(DY)_{ab}$ with $a<b$ is zero. For $D=JX$ the only nonzero products are all equal to two, at
\[
 (2,9),\ (2,11),\ (3,4),\ (3,8),\ (4,5),\ (5,11),\ (8,9).
\]
These checks use ordinary multiplication modulo four. For instance the central $6\times6$ block of $J$ can be inverted by row reduction with odd pivots, and $X^{-1}$ can be computed as
$X_0^{-1}-X_0^{-1}(X-X_0)X_0^{-1}$ since $X-X_0$ is even.

Now take $r=24$ and set
\[
 S=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 P=Y^t\otimes S,\quad L_3=J\otimes I_2,\quad L_4=JX\otimes S.
\]
Both $S$ and $I_2-S$ are invertible. Modulo two, $X-I_{12}$
is nilpotent by its block triangular form, so $I_{24}-X\otimes S$
is invertible, as is $L_3-L_4$ over $R$. For $D=J,JX$ we have
$Y^tD=DY$. In each case $D\otimes W$ and $DY\otimes SW$ are
alternating for $W=I_2,S$, respectively, since $W$ and $SW$ are
symmetric. The diagonal blocks of $DY\otimes SW$ vanish. Thus
the contraction in \eqref{eq:fourmatrix} multiplies the corresponding
size-twelve sum by
$\sum_{a,b}(W^{-1})_{ab}(SW)_{ab}=\operatorname{tr}(S)=1$.
The seven nonzero products therefore give $h_4=2$ in $R$.

\paragraph{The four local extensions.}
Let $V=R^r$, $Z=V\oplus V$, and use the four quotient maps
\[
 q_1(x,y)=y,\quad q_2(x,y)=x,\quad
 q_j(x,y)=x+L_j^{-1}y\quad(j=3,4).
\]
Every pair of maps gives an isomorphism $Z\to V^2$ by invertibility of $L_3,L_4,L_3-L_4$. In particular the four kernels are pairwise disjoint. Set $\epsilon_3=1$, $\epsilon_4=-1$, and let $E_j$ be the strictly upper triangular part of $\epsilon_j PL_j$. For $j=3,4$ define bilinear maps
\[
 b_j(z,z')=q_j(z)^t E_j q_j(z'),\qquad B_0=b_3+b_4 .
\]
The mixed commutator of $b_j$ on $((x,0),(0,y))$ is $x^t(E_j-E_j^t)L_j^{-1}y=\epsilon_j x^tPy$. Thus $B_0$ is symmetric on mixed pairs. Define $b_1,b_2$ as the negatives of the pure $y,y'$ and pure $x,x'$ terms of $B_0$, respectively.

Each $b_i$ is pulled back along $q_i$ from a bilinear map $c_i:V\times V\to R$. Then
\[
 f(x,y)=B_0((x,0),(0,y)),\qquad
 f(z+z')-f(z)-f(z')=\sum_{i=1}^4 b_i(z,z').
\]
Take $G_i=V\times R$ with multiplication
$(u,a)(v,b)=(u+v,a+b+c_i(u,v))$. Let $T$ consist of all tuples $((q_i(z),a_i))_{i=1}^4$ with $z\in Z$, $a_i\in R$, and put
\[
 H=\ker\left(T\longrightarrow R,\qquad (z,a)\longmapsto \sum_i a_i-f(z)\right).
\]
The identity for $f$ makes the displayed map a surjective homomorphism. Each $q_i$ is onto, and a spare axis entry can always be used
to enforce the defining equation, so $H$ is subdirect. It has class
two since each local extension has class at most two and $G_3$ is
nonabelian by the nonzero skew part $PL_3$. Varying any missing central entry proves equality on all proper projections.

Every pair projection is full. Thus $H^{[2]}=\prod_i G_i$,
whereas $T$ has just $|V|^2$ of the $|V|^4$ possible base tuples.
In $H^{[3]}$ the first two base entries determine $z$ and the triples through them force both remaining base entries, so $H^{[3]}=T$. Its axes are precisely the free copies of $R$ and $H$ meets each trivially. Thus the base in Section~\ref{relative} is $Z$ with the indicated four maps. Its common quotient is trivial.

\paragraph{An integral relation detecting the difference.}
In an additive group ring write $d(u)=[u]-[0]$. The rectangle
$d((u,0))d((0,v))$ in $\Z[Z]$ has zero first and second marginals.
Its mixed tensor, obtained by evaluating $(x,y)\mapsto xy^t$, is $uv^t$. Put $K_j=-L_j^{-1}$ and define
\[
 \lambda_j=\sum_{a<b} (K_j)_{ab}
 \left(d((e_a,0))d((0,L_je_b))-d((e_b,0))d((0,L_je_a))\right)
 \quad (j=3,4)
\]
using any integer lifts of the coefficients. The $j$th marginal is zero by commutativity. To see that $L_j^{-1}$ is alternating over $R$, put $y=L_jx$.
Then $y^tL_j^{-1}y=x^tL_j^t x=0$. The skew sum defining $\lambda_j$
therefore has mixed tensor $K_jL_j^t=I_r$.

Write $I$ for the augmentation ideal of $\mathbb Z[V]$. The fourth marginal of $\lambda_3-\lambda_4$ lies in $I^3$ because the image of a rectangle modulo $I^3$ is $d(u)d(L_4^{-1}v)$, biadditive in $u,v$ by $d(u+v)=d(u)+d(v)+d(u)d(v)$. It therefore factors through
$V\otimes_{\Z} V\simeq M_r(R)$ via $u\otimes v\mapsto uv^t$.
The two mixed tensors agree.

Since $\lambda_4$ has zero fourth marginal, the fourth marginal of $\lambda_3$ belongs to $I^3$. Write it as an integer linear combination of products $d(w_1)d(w_2)d(w_3)$. Lift each $w_i$ to $z_i\in\ker q_i$ with $q_4(z_i)=w_i$ using the pair isomorphism. Each product $d(z_1)d(z_2)d(z_3)$ has its first three marginals zero and mixed tensor zero, the latter by the third-difference identity for a bilinear function. Subtracting this lifted combination from $\lambda_3$ gives an integral relation $\lambda$ with all marginals zero and mixed tensor $I_r$.

Evaluating $f$ on $\lambda$ gives the trace of $E_3L_3^{-1}+E_4L_4^{-1}$. By alternation this equals $-h_3+h_4=2$.

Every pair of the $C_i=\ker q_i$ is complementary. They generate
$Z$, and every projection from their relation group onto a $C_i$ is
surjective. Therefore Theorem~\ref{descentthm}(ii), applied to $f$
reduced modulo two, puts all relation values in $2R$. The value just
computed gives equality. Proposition~\ref{three} puts every passing
point in $T$, so Theorem~\ref{relativeformula} gives both indices.
In particular the point with zero base and axis entries $(2,0,0,0)$
passes, whereas replacing $2$ by $1$ fails.

The formula $(u,a)^m=(mu,ma+\binom{m}{2}c_i(u,u))$ bounds
the exponent by eight. Since $Y\bmod 2\ne0$ and $L_3$ is invertible,
$E_3$ has an odd entry. For the sum $u$ of the corresponding basis
vectors, $(u,0)^4\ne1$ in $G_3$, a quotient of $H$.
\end{proof}
\subsection{Making the base recoverable from pairs}

\begin{theorem}[Sharpness in a pairwise determined base]\label{th:pairbase}
There is a finite subdirect group $H'$ of class two on four coordinates with
\[
    H'<\T(H')<T'=H'^{[2]}=H'^{[3]},\qquad
    [T':\T(H')]=[\T(H'):H']=2.
\]
Its translation group is $R=\mathbb Z/4\mathbb Z$ and the subgroup $U$ in \eqref{U} is $2R$.
\end{theorem}

\begin{proof}
With $r=24$ use $Z=R^r\oplus R^r$, $q_i$, $c_i$, and $f:Z\to R$ from Proposition~\ref{th:fourpoint}. We return to the notation $P$ for the group of relations in \eqref{kernel}. Put $C_i=\ker q_i$. Any two $C_i$ are complementary. In the notation of \eqref{kernel},
\[
     P=\ker\big(\textstyle\bigoplus_i C_i\to Z\big),\qquad
     P_i=\ker(P\to C_i).
\]
Solving for two entries shows $P\simeq R^{2r}$ and $P_i\simeq R^r$. Choose $D_i=(\mathbb Z/16\mathbb Z)^r$ and isomorphisms $j_i:P_i\to4D_i$. Define
\[
 P'=P\oplus\bigoplus_iD_i,\qquad
 W_i=\{x+j_i(x):x\in P_i\},\qquad C'_i=P'/W_i.
\]
The $W_i$ form a direct sum inside $P'$ by their separate $D_i$ components. Embed $P'$ diagonally by its four quotient maps in $V'=\bigoplus_i C_i'$ and set $Z'=V'/P'$. Each element of $P'$ supported in at most two slots is zero since two distinct $W_i$ meet trivially. Consequently the $C_i'$ embed in $Z'$ and meet pairwise trivially. Projection $P'\to P$ gives surjections $C_i'\to C_i$, $Z'\to Z$ and $Z'/C_i'\to Z/C_i$, compatible with the four quotient maps.

\paragraph{Reconstruction of the new base.}
Consider four pairwise intersecting cosets $z_i+C_i'$ in $Z'$ and lift the $z_i$ to $v_i\in V'$. For each pair there is a unique $p_{ij}\in P'$ such that $v_i-v_j-p_{ij}$ is supported on $\{i,j\}$. We have $p_{ji}=-p_{ij}$. The sum $p_{ij}+p_{jk}+p_{ki}$ lies in $W_l$ for the missing index $l$.

The alternating sum of the four oriented triangle sums is zero by cancellation of the edges. Independence of the four $W_l$ forces all triangle sums to vanish. Thus $p_{ij}=p_i-p_j$ for some $p_i\in P'$. The lifts $v_i-p_i$ now agree outside the two exceptional slots for each pair. In each slot take the common value from the other three lifts. The resulting element of $V'$ gives a point of all four cosets. Hence $Z'$ on its four quotients is determined by pairs.

\paragraph{Preservation of the obstruction.}
Let $D=\mathbb Q/\mathbb Z$. View $f$ in $D$ by $1\mapsto1/4$ and write $f'$ for its pullback to $Z'$, also retaining its original $R$-valued interpretation. The obstruction
$u\in H^2(P,E_3(D))$ of the descent calculation for $f$ is nonzero. Indeed the integral relation in Proposition~\ref{th:fourpoint} evaluates to $1/2$ in $D$. Pullback gives the corresponding class $u'$ for $f'$. This follows directly by pulling functions on every product of the $C_i$ back along $C_i'\to C_i$ and cochains back along $P'\to P$. These maps preserve the deletion sequences. In the new system
the stabilizer of zero in $C'_i$ is $W_i$, and its projection to
$P_i$ is an isomorphism. Thus under Shapiro's lemma each component
pulls back along $W_i\to P_i$. The exact sequence used here is
\[
 H^2(P,D)\longrightarrow\bigoplus_i H^2(P_i,D)
 \longrightarrow H^2(P,E_3(D))\longrightarrow H^3(P,D)
\]
and likewise for $P'$ and the $W_i$.

If the image of $u$ in $H^3(P,D)$ is nonzero, so is its pullback, since $P'\to P$ splits.

Otherwise $u$ is represented by four classes in $H^2(P_i,D)$ modulo restrictions of one class on $P$. By the commutator description of $H^2(-,D)$, their alternating forms have no simultaneous alternating extension to $P$.

Their pullbacks to $W_i$ still have none to $P'$. Indeed, for any alternating pairing $B'$ on $P'$ with values in $D$,
\[
 B'(x+j_i(x),y+j_i(y))=B'(x,y)\qquad(x,y\in P_i).
\]
The mixed terms vanish since $4P=0$ and $j_i(P_i)\subseteq4D_i$, and the remaining extra term vanishes since $16D_i=0$. A simultaneous extension on $P'$ would therefore give one on $P$ by restriction. This again proves $u'\ne0$.

\paragraph{The group relation.}
Pull each $c_i$ back to $Z'/C_i'$ and form the same local central extension by $R$ as in Proposition~\ref{th:fourpoint}. Let $T'$ be the relation over $Z'$ with all four central entries free. In $T'$ define $H'$ by $\sum_i a_i=f'(z')$ in $R$. The pulled-back identity for $f'$ makes this the kernel of a surjective homomorphism.

It maps onto the old $H$ and has class at most two, hence class exactly two. Changing a missing central entry proves equality of all proper projections. Pairwise reconstruction of $Z'$ now gives
$T'\subseteq H'^{[3]}\subseteq H'^{[2]}=T'$. The base has no axes and its four coordinate kernels generate $Z'$, so the common quotient $C$ is trivial.

Since $u'\ne0$, the function $f'$ in $D$ cannot be a sum of coordinate functions. It must be nonzero on some integral relation of the coordinate columns. Otherwise it would define a homomorphism on their lattice, extending to the ambient free abelian group by divisibility of $D$, and this would give such a sum. Consequently $U$ is nonzero. Corollary~\ref{necessary} puts it in $R[2]=2R$. Theorem~\ref{relativeformula} now gives both indices.
\end{proof}

\subsection{Prescribing the translation action}
\begin{proof}[Completion of the proof of Theorem B]
Theorem~\ref{relativeformula} gives the index and lattice formulas,
and Corollary~\ref{necessary} proves necessity. We construct examples
for all allowed data.

Take the abelian base $Z'$ of Theorem~\ref{th:pairbase}, with quotient maps $\rho_i:Z'\to E_i=Z'/C_i'$, normalized offset $f':Z'\to R=\mathbb Z/4\mathbb Z$ and local biadditive cocycles $c_i':E_i^2\to R$. The base is determined by pairs, its coordinate kernels generate it, it has no nontrivial axis, and the evaluations of $f'$ on integral marginal relations form $2R$.

Choose an $\mathbb F_2$-basis $u_1,\ldots,u_d$ of $U$. For each $j$ choose $a_j\in A$ with $2a_j=u_j$. Then $4a_j=0$. Set
\[
       J=C\times\{1,\ldots,d\},\qquad
       N=(Z')^J,\qquad N_i=E_i^J .
\]
Use coordinatewise quotient maps $\rho_i^J:N\to N_i$ and let $C$ permute the copies by left translation, so $(h v)_{g,j}=v_{h^{-1}g,j}$. Define
\begin{align*}
 F(v)&=\sum_{(g,j)\in J} f'(v_{g,j})\,\sigma(g)a_j,\\
 d_i(x,y)&=\sum_{(g,j)\in J} c_i'(x_{g,j},y_{g,j})\,\sigma(g)a_j .
\end{align*}
The scalar multiples by $R$ are well defined because all weights are killed by four. Both formulas are $C$-equivariant for $\sigma$, and
\[
 F(v+w)-F(v)-F(w)=\sum_i d_i(\rho_i^J v,\rho_i^J w).
\]

Form the local central extension $N_i\times A$ with cocycle $d_i$, and take its semidirect product with $C$ using the displayed actions. Its multiplication is
\[
 (x,a,h)(y,b,k)=(x+hy,\ a+\sigma(h)b+d_i(x,hy),\ hk).
\]
In the product of these four groups put
\[
 T=\{((\rho_i^J v,b_i,h))_i:v\in N,\ b_i\in A,\ h\in C\},
 \qquad H=\{t\in T:\ \textstyle\sum_i b_i=F(v)\}.
\]
The difference $\sum_i b_i-F(v)$ is a crossed homomorphism with action through $h$, by the last two identities. Its zero set is a subgroup. Both groups project onto all four local groups. Changing any missing $b_i$ proves agreement on all proper projections, and $H<T$ since $A\ne0$.

The base $B=N\rtimes C$ is determined by its pairs. The four $C$ entries must coincide, and the $N$ entries are recovered separately in every copy of $Z'$. Consequently $T=H^{[3]}=H^{[2]}$.

The base has no axes. Its coordinate kernels generate $N$ since they do so in every copy, so $B^0=N$ and the common quotient is precisely $C$.

The axes of $T$ are the four copies of $A$, meeting $H$ trivially, with conjugation action $\sigma$. In the sections $(x,h)\mapsto(x,0,h)$ the offset is exactly $F(v)$.

Finally any integral relation on the identity fiber projects to an integral relation in every copy of $Z'$. Its evaluation under $F$ therefore lies in the subgroup generated by the $\sigma(g)u_j$, which is $U$.

Conversely a relation evaluating to $2\in R$ supported in the copy $(1,j)$, with every other copy fixed at zero, gives $u_j$. This proves equality.

If $U=0$, the empty products give trivial $N,N_i$, and the same construction uses just the common $C$ entry and four free translation coordinates.
\end{proof}

For example, take $A=(\Z/4)^d$ and $C=1$. All binary subspaces of $2A$ occur. A subspace of dimension $s$ gives exactly $2^s$ cosets passing the integral test, including $H$, out of $4^d$ cosets in $T$. At $s=d$ the indices $[\T(H):H]$ and $[T:\T(H)]$ coincide. More generally, $|U|^2\le |2A|\,|A[2]|=|A|$, so
\[
 [T:H]=|A|\le |A/U|^2\le |L_T/L_H|^2 .
\]
Since $|A/U|>1$, equality throughout requires $C=1$ and $|U|^2=|A|$.
These conditions hold in the example with $s=d$.

\begin{proof}[Completion of the proof of Theorem A]
Proposition~\ref{three} and the scalar example settle the first
minimum. For the two equal indices take $C=1$, $A=(\Z/4)^d$
and $U=2A$ in the construction. Equivalently, take $d$ copies of
Theorem~\ref{th:pairbase} grouped by coordinate. The result
still has class two. Corollary~\ref{necessary} excludes complete
failure on four coordinates. Since $\Omega(H)=0$ implies
$\T(H)=H^{[2]}$, it also excludes the third condition. The examples
of Section~\ref{stars} attain both remaining minima.
\end{proof}

\section{Block size and modular precision}\label{precision}

In this section $H$ can be any subgroup of the product. Replacing
each factor by $\pi_iH$ loses no passing tuple, since even the
singleton test excludes an absent value. For $a\ge1$ demand one vector of coefficients in \eqref{test}
for the marginals $[\pi_J t]$ on \emph{all} blocks $1\le |J|\le a$.
Call the passing group $\T_a(H)$ over $\Z$, and $\T_{a,m}(H)$
modulo $m\ge2$. Use the free modules on the full coordinate products.
Thus $\T_1(H)=\T(H)$. These are subgroups by convolution.
\begin{proposition}\label{grouping}
For every finite group relation as above,
\[
        \T_{a,m}(H)\le H^{[2a]},\qquad \T_a(H)\le H^{[3a]} .
\]
Moreover $\T_{a,m}(H)=\T_a(H)$ whenever $|H|$ divides $m$.
For $4\le n\le6$ the least uniform block size for the integer test
is two.
\end{proposition}
\begin{proof}
Every passing block value must occur, since a missing value has coefficient zero in every column. View the image of $H$ on the
list of all tested blocks as a new subdirect product of the block
images, isomorphic to $H$ since all singletons occur.
Pairwise compatibility for the modular test and triple compatibility
for the integer test follow from Section~\ref{arith} and
Proposition~\ref{three}, respectively. Partition a set of at most $2a$ or $3a$ indices into at most two or three blocks of size at most $a$, respectively. Proposition~\ref{tors} on the new
product gives the modular equality. The lower bounds follow from
Theorem~A.
\end{proof}

Finite differences and binomial functions provide degree bounds
for maps between abelian groups \cite{AM,Schauz}. We use truncated
binomial expansions to obtain a bound on the number of coordinates
in a common marginal test, and construct a matching lift in the
group ring. For abelian $p$-groups a smaller modulus can be compensated for by
increasing the block size. We give both the exact uniform cost and
the shortest length forcing it.
\begin{theorem}\label{precisionthm}
Let $G=\prod_i G_i$ be a product of finite abelian $p$-groups,
$H\le G$, and $a,b\ge1$. Put $s=\lfloor\log_p a\rfloor$. Then
\begin{equation}\label{eq:precision}
             \T_{a,p^b}(H)\subseteq H+p^{b+s}G.
\end{equation}
Equality holds for the sum-zero subgroup on $n$ copies of $\Z/p^e$
whenever $n\ge a+p^{s+1}$. For $e\ge1$, the least positive $a$
ensuring $\T_{a,p^b}(H)=H$ for every $n$ and every subgroup of
every such product of exponent dividing $p^e$ is
$w=p^{\max(e-b,0)}$. When $w>1$ the shortest length at which $w$
is necessary is $2w-1$.
\end{theorem}

\begin{proof}
Let $\ell=p^s$ and $m=b+s$. Every homomorphism $G/H\to\mathbb Z/p^m$ induces a homomorphism $\chi$ on $G$ which is a sum of coordinate functions. Consider the truncated polynomial
\[
             (1+X)^{\chi(t)}\in(\mathbb Z/p^b)[X]/(X^{\ell+1}).
\]
This is well defined. For $1\le j\le \ell$ one has $v_p\binom{p^m}{j}\ge m-v_p(j)\ge b$, by taking out the factor $p^m/j$. Each coefficient is a sum of functions depending on at most $\ell$ entries, by multiplying the separate coordinate polynomials. A common marginal lift of $t$ therefore forces this polynomial to equal $1$, its value everywhere on $H$, since the coefficients of the lift sum to one.

If a nonzero representative $u$ of $\chi(t)$ has valuation $h<m$, take $j=p^{\min(h,s)}$. Then $v_p\binom{u}{j}=h-\min(h,s)<b$. Indeed $\binom{u-1}{j-1}$ is a unit, as follows by comparing valuations of $u-i$ and $i$ for $0<i<j$. This contradicts the polynomial equality.

Characters to $\mathbb Z/p^m$ separate the elements of $(G/H)/p^m(G/H)$ by cyclic decomposition, proving \eqref{eq:precision}.

\paragraph{A matching lift for the sum-zero subgroup.}
Put $d=p^{s+1}>a$ and suppose $n\ge d+a$. Distinguish the last of the $n$ coordinates and choose $d+a-1$ others, indexed by $I$. Write $g_i$ for the generator in coordinate $i$, now in multiplicative group-algebra notation.

Consider
\[
           P=1+\sum_{\substack{S\subseteq I\\ |S|=d}}
                        \prod_{i\in S}(g_n g_i^{-1}-1)\in\Z[H].
\]
On any tested block omitting $n$ every summand after the initial
one vanishes since $d>a$. On a block containing $n$, expand each
factor as $(g_n-1)+g_n(g_i^{-1}-1)$. For a fixed set of $j$ indices
where the second term is chosen, that term vanishes unless all $j$
are in the block. Hence $j\le a-1$. The number of occurrences is
\[
 \binom{d+a-1-j}{a-1}\equiv
 \begin{cases}1&j=0,\\0&1\le j\le a-1\end{cases}\pmod p,
\]
by taking the coefficient of $X^{a-1}$ in
$(1+X^d)(1+X)^{a-1-j}$ over $\F_p$. Thus every tested marginal
agrees modulo $p$ with that of $g_n^d=1+(g_n-1)^d$ in characteristic $p$.

In a commutative group ring raising to the $p$th power improves
a congruence modulo $p^j$, $j\ge1$, to one modulo $p^{j+1}$.
Hence $P^{p^{b-1}}$ gives the required lift for $g_n^{p^{b+s}}$
modulo $p^b$. This point together with $H$ generates the right
side of \eqref{eq:precision}. 
\paragraph{Optimal block size and length.}
Taking $a=w$ proves uniform sufficiency
by the containment. If $e\le b$ this is already the smallest
positive block size. For $e>b$, set $a=w-1$. Then $s=e-b-1$,
$d=w$, and the point has nonzero sum $p^{e-1}$ when $n=2w-1$.
For $n\le 2(w-1)$, Proposition~\ref{grouping} gives
$\T_{w-1,p^b}(H)\le H^{[2(w-1)]}=H$, excluding every shorter product.
\end{proof}

\begin{example}
On the sum-zero subgroup of $(\Z/8)^7$, the least block sizes
modulo $2,4,8$ are respectively $4,2,1$. Modulo two even simultaneous
triple marginals can miss a sum of four. In contrast, every proper
projection is full, so separate membership tests require all seven
coordinates.
\end{example}

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}